\documentclass[12pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,wasysym,calc,verbatim,enumitem,tikz,pgfplots,url,mathrsfs,fullpage,bbm}
\usepackage{xcolor}
\usepackage{comment}

\newtheorem{mytheo}{Theorem}[section]

\newtheorem{myrem}[mytheo]{Remark}
\newtheorem{mylem}[mytheo]{Lemma}
\newtheorem{mycoro}[mytheo]{Corollary}
\newtheorem{mypropo}[mytheo]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}

\usepackage[colorlinks = true,
            linkcolor  = blue,
            citecolor  = blue,
            urlcolor   = blue,
            bookmarks  = true]{hyperref}

\numberwithin{equation}{section}

\usepackage[backend=biber, style=numeric, citestyle=numeric-comp]{biblatex}
\DeclareFieldFormat{labelnumberwidth}{\mkbibbrackets{#1}}
\DeclareNameAlias{author}{family-given}
\DeclareFieldFormat*{title}{#1}
\AtEveryBibitem{%
  \clearfield{issn}
  \clearfield{url}
  \clearfield{eprint}
}
\renewbibmacro{in:}{}
\DeclareFieldFormat[article]{volume}{\textbf{#1}}
\DeclareFieldFormat[article]{number}{\textbf{#1}}
\renewbibmacro*{volume+number+eid}{%
  \printfield{volume}%
  \iffieldundef{number}
    {}%
    {\printtext[parens]{\printfield{number}}}%
  \setunit{\addcomma\space}%
  \printfield{eid}}
\DeclareFieldFormat[journal]{journaltitle}{\mkbibemph{#1}}
\DeclareNameAlias{author}{family-given}
\DeclareNameAlias{editor}{family-given}

\DeclareDelimFormat{namedelim}{\addcomma\space}
\DeclareFieldFormat[article,incollection,inproceedings,book]{giveninit}{\mkbibnamegiven{#1}}
\DeclareNameFormat{family-given}{%
  \usebibmacro{name:family-given}
    {\namepartfamily}
    {\namepartgiveni}
    {\namepartprefix}
    {\namepartsuffix}%
  \usebibmacro{name:andothers}}
\DeclareFieldFormat{pages}{#1}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vertp}{\operatorname{vert}}

\newcommand{\DeltaK}{\Delta}

\allowdisplaybreaks[4]
\begin{document}

\title{Few Translates via Period Lattices}

\author{Zeyan Song}
\address{Shandong University, Jinan, China}
\email{zeyansong8@gmail.com}
\date{}

\begin{abstract}
For every full-dimensional polytope $P\subseteq\R^d$, we construct a set
$T\subseteq\vertp(P)$ with $|T|\leq 2d$ such that every finite nonempty
$A\subseteq P$ satisfies
$|A+T|\geq(d+1)|A|-\binom{d+2}{3}$. In particular, this gives a
few-translates form of Freiman's lemma with a linear translate budget and an
explicit cubic error term.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

For a finite nonempty set $A\subseteq\R$, the elementary sumset inequality
\begin{equation}\label{eq:one-dimensional-sumset}
  |A+A|\geq 2|A|-1
\end{equation}
is sharp. In fact, this lower bound can be recovered using only two translates
from $A$. If $a_- = \min A$ and $a_+ = \max A$, then
$(A+a_- )\cap(A+a_+)=\{a_-+a_+\}$, and hence
\begin{equation}\label{eq:endpoint-translates}
  |A+\{a_-,a_+\}|=2|A|-1.
\end{equation}
Thus, in dimension one, the full sumset can be replaced by the sum with a
two-point subset of $A$. The same extremal-point argument gives a two-translate
bound of $2|A|-1$ for finite subsets of $\R^d$, by choosing a linear
functional with distinct values on the points of $A$. In higher dimensions,
however, this does not capture the dimension-dependent growth in Freiman's
lemma.

Recall that if $A\subseteq\R^d$ has affine dimension $d$, then Freiman's
lemma gives
\begin{equation}\label{eq:freiman-lemma}
  |A+A|\geq(d+1)|A|-\binom{d+1}{2};
\end{equation}
see, for example, \cite{Freiman}. This leads to the following natural
question: can one recover the leading coefficient $d+1$ in
\eqref{eq:freiman-lemma} by using only a small subset of $A$ as the set of
translates? More precisely, can one find $T\subseteq A$ with $|T|=O(d)$ such
that
\[
  |A+T|\geq(d+1)|A|-O(d^C)
\]
for some absolute constant $C$?

This question arose in the study of sparse random Cayley sum graphs. Given
$S\subseteq\Z_n$, let $\Gamma_S$ be the graph with vertex set $\Z_n$ in
which distinct vertices $x,y$ are adjacent when $x+y\in S$. If $S$ is chosen
by including each element of $\Z_n$ independently with probability $p$, then
a set $X\subseteq\Z_n$ is independent in $\Gamma_S$ precisely when its
restricted sumset
\[
  X\widehat{+}X:=\{x+y:x,y\in X,\ x\neq y\}
\]
is disjoint from $S$. Consequently,
\[
  \mathbb P(X\text{ is independent in }\Gamma_S)
  =(1-p)^{|X\widehat{+}X|}.
\]
The problem of estimating the independence number therefore leads to counting
sets with prescribed additive doubling. Green \cite{Green05} initiated this
approach, and Green and Morris \cite{GreenMorris} obtained the sharp
asymptotic result in the case $p=1/2$. Campos, Dahia, and Marciano
\cite{CDM} extended this line of work to sparse random Cayley sum graphs and
proved, for prime $n$ and $p\geq(\log n)^{-1/80}$, that
\[
  \alpha(\Gamma_S)=(2+o(1))\log_{1/(1-p)}n
\]
with high probability. A key ingredient in their treatment of the low-doubling
regime is a few-translates form of Freiman's lemma: it supplies a small set of
translates that yields a large sumset, and is used in their supersaturation
argument and the subsequent construction of fingerprints.

Campos, Dahia, and Marciano \cite[Theorem~1.3]{CDM} proved an approximate
version of this principle. If $X\subseteq\R^d$ has affine dimension at
least $r$ and $\gamma>r^{-1/3}$, then there is $T\subseteq X$ such that
\[
  |T|\leq\frac{4(r+1)}{\gamma},
  \qquad
  |X+T|\geq\frac{1-5\gamma}{2}(r+1)|X|.
\]
Jing and Mudgal \cite[Theorem~1.2]{JM} subsequently obtained the exact leading
coefficient $d+1$ for full-dimensional sets in $\R^d$, with an additive loss
of $5(d+1)^3$, but with a translate budget depending on $d$. Recent progress on Freiman-type inequalities via few translates was made by Campos, Dahia, and Marciano \cite{campos2026counting}. In particular, they obtained a polynomial bound on the number of translates in terms of the rank, while recovering an asymptotically sharp Freiman-type lower bound. Campos, Dahia, and Marciano formulated the conjecture that the number of translates can be made linear in the dimension: there should be an absolute constant $C$ such
that every finite full-dimensional $X\subseteq\R^d$ contains
$T$ with $|T|\leq Cd$ and
\begin{equation}\label{eq:CDM-conjecture}
  |X+T|\geq(d+1)|X|-d^C.
\end{equation}
This is Conjecture~10.1 of \cite{CDM}.

Our main result proves this conjecture with an explicit translate budget and
error term. It is stated in a form that is uniform over all finite subsets of
a fixed polytope.

\begin{mytheo}\label{thm:main}
Let $P\subseteq\R^d$ be a full-dimensional polytope, where $d\geq1$. There
is a set $T\subseteq\vertp(P)$ with $|T|\leq2d$ such that every finite
nonempty set $A\subseteq P$ satisfies
\begin{equation}\label{eq:main}
  |A+T|\geq(d+1)|A|-\binom{d+2}{3}.
\end{equation}
\end{mytheo}

Taking $P=\conv X$ and $A=X$ shows that Theorem~\ref{thm:main} proves
\eqref{eq:CDM-conjecture}. Indeed, $\vertp(P)\subseteq X$, and the same
set $T$ works for every finite subset of $P$.

There is also a connection with the Polynomial Freiman--Ruzsa conjecture.
Gowers, Green, Manners, and Tao \cite{GGMT} proved Marton's conjecture, the
Polynomial Freiman--Ruzsa conjecture over finite fields in characteristic
two. Green, Manners, and Tao \cite[Corollary~1.12]{GMT} showed that this
implies the weak Polynomial Freiman--Ruzsa statement over $\Z^D$: if
$X\subseteq\Z^D$ has doubling constant
$\sigma[X]:=|X+X|/|X|\leq K$, then there is $X'\subseteq X$ such that
\[
  |X'|\geq K^{-O(1)}|X|,
  \qquad
  \dim_{\mathrm{aff}}(X')\ll\log K.
\]
Campos, Dahia, and Marciano observed that this weak form of PFR, combined
with a variation of their weighted Freiman lemma, yields a few-translates
bound of the form
$|X+T|\geq(d+1-O(\log d))|X|$ with $|T|\leq d^C$ for an absolute
constant $C$. They also remarked that their conjecture should not require
results as deep as variants of PFR. Theorem~\ref{thm:main} confirms this
expectation: the exact leading coefficient and a linear translate budget
follow from a direct geometric and lattice-theoretic argument.

\subsection{Outline of the proof}

The proof starts with a period-counting inequality. If $a,b\in T$ and
$h=b-a$ has infinite order, then passing to the quotient by $\Z h$ gives
\[
  |A+T|\geq |A|+|\pi(A+T)|,
\]
where $\pi$ is the quotient map. Iterating this inequality along $d$ linearly
independent differences $h_1,\ldots,h_d$ yields a lower bound for $|A+T|$
in terms of the cardinalities of the successive quotient images of $A$.

The geometric input is a lattice adapted to the difference body $P-P$. We
construct a maximum-determinant basis $h_1,\ldots,h_d$ consisting of
vertices of $P-P$ such that every nonzero lattice point in $P-P$ is again a
vertex. Since every vertex of $P-P$ has a unique representation as a
 difference of two vertices of $P$, choosing the endpoints of the $h_i$ as
translates ensures that each nonzero period can identify at most one
unordered pair of points of $A$.

It remains to count the possible period directions in each intermediate
lattice. In the coordinates given by the maximum-determinant basis, the
corresponding integer vectors form the columns of a totally unimodular
matrix. Heller's column bound \cite{Heller} gives at most
$\binom{i+1}{2}$ nonzero directions in the $i$-th intermediate lattice.
This bounds the loss under each quotient map, and summing these estimates
proves Theorem~\ref{thm:main}.

\subsection{Notation}

All groups are written additively. For an element $h$ of an abelian group,
$\Z h$ denotes the cyclic subgroup generated by $h$. If $\Lambda$ is a
subgroup of $G$, then $\pi_\Lambda:G\to G/\Lambda$ denotes the quotient
map, and $\pi_\Lambda A$ denotes the image of $A$ under this map. When the
subgroup is clear from context, we simply write $\pi A$. For subsets
$A,B\subseteq G$, we write $A+B=\{a+b:a\in A,\ b\in B\}$. For a
polytope $P$, $\vertp(P)$ denotes its vertex set, and $\conv X$ denotes the
convex hull of $X$. We write $|A|$ for the cardinality of a finite set and
$\dim_{\mathrm{aff}}(A)$ for its affine dimension.

\section{Periods and a vertex lattice}

We first record the counting principle that allows us to pass to successive
quotients.

\begin{mylem}[Counting after taking a period]\label{lem:period}
Let $A,S$ be finite nonempty subsets of an abelian group $G$. Suppose that
$a,b\in S$ and that $h=b-a$ has infinite order. If
$\pi:G\to G/\Z h$ is the quotient map, then
\begin{equation}\label{eq:period}
  \abs{A+S}\geq \abs{A}+\abs{\pi(A+S)}.
\end{equation}
\end{mylem}

\begin{proof}
Consider a coset of $\Z h$ that meets $A$, and write the points of $A$ in
this coset as $x+mh$, where $m$ ranges over a finite subset of $\Z$. Let
$m_0$ be the largest such integer. The point
$x+m_0h+b=x+(m_0+1)h+a$ belongs to $A+b$ but not to $A+a$: otherwise
$x+(m_0+1)h$ would belong to $A$, contrary to the maximality of $m_0$.
Thus each occupied $\Z h$-coset of $A$ supplies a point of
$(A+b)\setminus(A+a)$. These points lie over the distinct elements of
$\pi A+\pi a$, so
\[
  \abs{A+\{a,b\}}\geq \abs{A}+\abs{\pi A}.
\]

Now $A+\{a,b\}\subseteq A+S$. The points just counted lie over the
$\abs{\pi A}$ elements of $\pi A+\pi a$. Every other element of
$\pi(A+S)$ has at least one preimage in $A+S$, in a quotient coset not yet
counted. Adding these points proves~\eqref{eq:period}.
\end{proof}

\begin{mycoro}\label{cor:iterated-period}
Let $h_1,\ldots,h_d$ be linearly independent vectors in $\R^d$. Suppose that
$T$ contains points $a_j,b_j$ with $h_j=b_j-a_j$ for each $j$. Set
\[
  \Gamma_0=\{0\},\qquad
  \Gamma_i=\sum_{j=1}^i\Z h_j\quad(1\leq i\leq d),
\]
and let $\pi_i:\R^d\to\R^d/\Gamma_i$ be the quotient map. Then every finite
nonempty $A\subseteq\R^d$ satisfies
\begin{equation}\label{eq:iterated-period}
  \abs{A+T}\geq\sum_{i=0}^d\abs{\pi_i A}.
\end{equation}
\end{mycoro}

\begin{proof}
For each $i$, linear independence implies that the image of $h_i$ has
infinite order in the quotient group $\R^d/\Gamma_{i-1}$. Apply
Lemma~\ref{lem:period} in this quotient group to the images of $A$ and $T$,
using the two elements represented by $a_i$ and $b_i$. We obtain
\[
  \abs{\pi_{i-1}(A+T)}
  \geq \abs{\pi_{i-1}A}+\abs{\pi_i(A+T)}.
\]
Summing these inequalities for $1\leq i\leq d$ gives
\[
  \abs{A+T}\geq\sum_{i=0}^{d-1}\abs{\pi_i A}+\abs{\pi_d(A+T)}.
\]
Since $\abs{\pi_d(A+T)}\geq\abs{\pi_d A}$, this is
\eqref{eq:iterated-period}.
\end{proof}

We next construct a lattice adapted to a centrally symmetric polytope.
For a full-dimensional polytope $K=-K\subseteq\R^r$, define
\begin{equation}\label{eq:delta}
  \DeltaK(K)=\max_{z_1,\ldots,z_r\in K}
  \abs{\det(z_1,\ldots,z_r)}.
\end{equation}

\begin{mylem}[A vertex lattice in a symmetric polytope]\label{lem:vertex-lattice}
Let $K=-K\subseteq\R^r$ be a full-dimensional polytope. There is a basis
$h_1,\ldots,h_r$ of $\R^r$ such that
\[
  h_1,\ldots,h_r\in\vertp(K),\qquad
  \abs{\det(h_1,\ldots,h_r)}=\DeltaK(K),
\]
and, for the lattice $\Gamma=\sum_{j=1}^r\Z h_j$,
\begin{equation}\label{eq:vertex-lattice}
  (K\cap\Gamma)\setminus\{0\}\subseteq\vertp(K).
\end{equation}
\end{mylem}

\begin{proof}
We argue by induction on $r$. The assertion is immediate for $r=1$, by
taking an endpoint of the interval $K$.

Suppose that $r\geq2$. By multilinearity of the determinant, a tuple
attaining $\DeltaK(K)$ may be chosen among the vertices of $K$. Fix one
vertex $v$ in such a tuple. After a linear change of coordinates, we may
assume that $v=(0,1)\in\R^{r-1}\times\R$. Let $K'$ be the projection of
$K$ onto the first $r-1$ coordinates. Then
\begin{equation}\label{eq:delta-projection}
  \DeltaK(K')=\DeltaK(K).
\end{equation}
Indeed, lifting any $r-1$ points of $K'$ to $K$ and appending $v$ shows
that $\DeltaK(K')\leq\DeltaK(K)$. Conversely, the maximizing tuple
chosen above contains $v$, and projecting its other $r-1$ members preserves
its determinant. This gives the reverse inequality.

By induction, there is a maximum-determinant basis of $K'$ generating a
lattice $\Gamma'$ such that
\[
  F=(K'\cap\Gamma')\setminus\{0\}\subseteq\vertp(K').
\]
The set $F$ is finite and symmetric. Choose a linear functional $\eta$ that
is nonzero on every point of $F$, and put
\[
  F^+=\{p\in F:\eta(p)>0\}.
\]
The vectors in $F^+$ span $\R^{r-1}$. For $p\in F^+$, let
\[
  u(p)=\max\{t\in\R:(p,t)\in K\}.
\]
Consider the set of linear functionals $\ell$ on $\R^{r-1}$ satisfying
\begin{equation}\label{eq:tight-constraints}
  \ell(p)\geq u(p)\qquad(p\in F^+).
\end{equation}
This set is nonempty, since a sufficiently large positive multiple of
$\eta$ is feasible. We claim that there is a feasible $\ell$ for which
$r-1$ linearly independent constraints in~\eqref{eq:tight-constraints}
are equalities.

To see this, start with any feasible $\ell$. If the vectors corresponding
to its tight constraints do not span $\R^{r-1}$, choose a nonzero linear
functional $\delta$ that vanishes on their span. Since $F^+$ spans
$\R^{r-1}$, there is a vector $p\in F^+$ with $\delta(p)\neq0$; after
replacing $\delta$ by $-\delta$ if necessary, assume that $\delta(p)<0$
for at least one currently non-tight constraint. Move from $\ell$ in the
 direction $\delta$ until the first new constraint becomes tight. The
previous tight constraints remain tight, and the new tight vector is
outside their span. Repeating this procedure gives the claim.

Choose linearly independent $p_1,\ldots,p_{r-1}\in F^+$ for which
\[
  \ell(p_j)=u(p_j),\qquad 1\leq j<r.
\]
Since each $p_j$ belongs to $\Gamma'$, the determinant of these vectors
relative to a basis of $\Gamma'$ is a nonzero integer. Its absolute value
is at most one by the maximality of the determinant of the inductive
basis in $K'$. It is therefore equal to one, so
$p_1,\ldots,p_{r-1}$ also form a basis of $\Gamma'$. Set
\[
  h_j=(p_j,\ell(p_j))\quad(1\leq j<r),\qquad h_r=v.
\]
Each $h_j$ with $j<r$ is the upper endpoint of the fibre of $K$ over the
vertex $p_j$ of $K'$, and hence is a vertex of $K$. The new basis has
determinant $\DeltaK(K)$ by~\eqref{eq:delta-projection}.

Let $\Gamma=\sum_{j=1}^r\Z h_j$. Since $p_1,\ldots,p_{r-1}$ form a basis
of $\Gamma'$, we have
\[
  \Gamma=\{(p,\ell(p)+m):p\in\Gamma',\ m\in\Z\}.
\]
If $(y,t)\in K$, replacing $h_r$ by $(y,t)$ in the maximum-determinant
basis gives
\begin{equation}\label{eq:height-bound}
  \abs{t-\ell(y)}\leq1.
\end{equation}
In particular, if $u(y)$ and $l(y)$ denote the upper and lower endpoints of
the fibre of $K$ over $y\in K'$, then
\[
  u(y)\leq\ell(y)+1,
  \qquad
  l(y)\geq\ell(y)-1.
\]

Now let $(p,\ell(p)+m)\in K\cap\Gamma$, where $p\in\Gamma'$ and
$m\in\Z$. Since $p\in K'$, we have $p\in F\cup\{0\}$. By
\eqref{eq:height-bound}, $m\in\{-1,0,1\}$. If $m=1$, the point is the
upper endpoint over $p$, because its height is $\ell(p)+1$ and
$u(p)\leq\ell(p)+1$. Similarly, if $m=-1$, it is the lower endpoint over
$p$. If $m=0$ and $p\in F^+$, then
$\ell(p)\geq u(p)$ by~\eqref{eq:tight-constraints}; since
$(p,\ell(p))\in K$, equality holds, so the point is the upper endpoint.
If $m=0$ and $p\in-F^+$, symmetry gives that it is the lower endpoint.
Finally, over $p=0$ the only possible nonzero points are $(0,1)=v$ and
$(0,-1)=-v$.

Every point of $F$ is a vertex of $K'$. Any endpoint of a fibre of $K$
over a vertex of $K'$ is a vertex of $K$: a convex decomposition would
project to a convex decomposition of that vertex, forcing both points to
lie in the same fibre, where the endpoint is extreme. Thus every nonzero
point of $K\cap\Gamma$ is a vertex of $K$, proving~\eqref{eq:vertex-lattice}.
\end{proof}

\section{Totally unimodular matrices}

We use the following column bound, due to Heller \cite{Heller}. A matrix is
\emph{totally unimodular} if every square minor belongs to
$\{0,1,-1\}$.

\begin{mylem}[Heller's column bound]\label{lem:heller}
An integer totally unimodular matrix with $r$ rows has at most
$\binom{r+1}{2}$ distinct nonzero columns, up to sign.
\end{mylem}

\begin{proof}
We argue by induction on $r$. Delete zero columns, repeated columns, and
columns that are negatives of one another. Project each remaining column
onto its first $r-1$ coordinates. By induction, there are at most
$\binom{r}{2}$ distinct nonzero projected columns up to sign. There is at
most one nonzero column direction whose projection is zero.

Fix an orientation for each nonzero projected direction $p$, changing the
signs of the corresponding columns if necessary. Thus the columns above
this direction have the form $(p,t)$. There are at most two possible
heights. Indeed, some coordinate $p_j$ equals $1$ or $-1$, and the
$2\times2$ minor formed from row $j$ and the last row, using two lifts
$(p,t)$ and $(p,t')$, is $p_j(t'-t)$. Total unimodularity implies
$\abs{t'-t}\leq1$. Since the heights are integers, there are at most two
of them.

We claim that the projected directions having two lifts are linearly
independent. Otherwise, choose a minimally dependent collection
$p_1,\ldots,p_k$. Since the projected directions are distinct up to sign
and have entries in $\{-1,0,1\}$, we have $k\geq3$. Choose $k-1$ rows on
which the matrix with columns $p_1,\ldots,p_k$ has rank $k-1$. The signed
maximal minors of this $(k-1)\times k$ matrix form a nonzero kernel
vector $(\varepsilon_1,\ldots,\varepsilon_k)$. Minimality of the
dependence makes every coordinate nonzero, and total unimodularity gives
$\varepsilon_j\in\{-1,1\}$ for every $j$.

Append the last row and choose one of the two lifts above each $p_j$.
The resulting $k\times k$ determinant has the form
\[
  D=\sum_{j=1}^k\varepsilon_j t_j.
\]
Each $t_j$ can be chosen independently from two consecutive integers.
Consequently, the largest and smallest possible values of $D$ differ by
$k\geq3$. On the other hand, every such determinant is a square minor of
the original totally unimodular matrix, so it belongs to
$\{-1,0,1\}$; its range can therefore have length at most two. This is a
contradiction.

There are thus at most $r-1$ projected directions with two lifts. The
number of nonzero columns up to sign is at most
\[
  \binom{r}{2}+(r-1)+1=\binom{r+1}{2},
\]
where the final term accounts for a possible nonzero column projecting to
zero. This completes the induction.
\end{proof}

\section{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:vertex-lattice} to the difference body
$K=P-P$. We obtain a maximum-determinant basis
$h_1,\ldots,h_d\in\vertp(K)$ and the lattice
$\Gamma=\sum_{j=1}^d\Z h_j$ such that
\[
  (K\cap\Gamma)\setminus\{0\}\subseteq\vertp(K).
\]
Every vertex $h$ of $K=P-P$ has a unique representation
\begin{equation}\label{eq:unique-difference}
  h=x-y,\qquad x,y\in P.
\end{equation}
Moreover, both $x$ and $y$ are vertices of $P$. To see this, choose a
linear functional exposing $h$ as the unique maximizer on $K$. If
$h=x-y$, then $x$ maximizes this functional on $P$ and $y$ minimizes it.
If either extremal face contained another point, keeping the other
endpoint fixed would give a second maximizer on $K$, a contradiction.
Thus the representation~\eqref{eq:unique-difference} is unique.

For each $j$, write $h_j=x_j-y_j$ with $x_j,y_j\in\vertp(P)$, and set
\[
  T=\{x_j,y_j:1\leq j\leq d\}.
\]
Then $T\subseteq\vertp(P)$ and $\abs{T}\leq2d$. Define
$\Gamma_i=\sum_{j=1}^i\Z h_j$ and let $\pi_i$ be the quotient map modulo
$\Gamma_i$, with $\Gamma_0=\{0\}$. By
Corollary~\ref{cor:iterated-period},
\begin{equation}\label{eq:main-period-sum}
  \abs{A+T}\geq\sum_{i=0}^d\abs{\pi_i A}.
\end{equation}
It remains to estimate the loss in cardinality under each quotient map.

Fix $1\leq i\leq d$. Express vectors in the basis
$h_1,\ldots,h_d$. Every point of $K\cap\Gamma_i$ then has integer
coordinates in the first $i$ positions and zero coordinates thereafter.
Form the integer matrix $M_i$ whose columns are these coordinate vectors.
In these coordinates, the maximum determinant of $K$ is one. We claim
that $M_i$ is totally unimodular. Indeed, consider any square
minor of order $s$, using a row set $I\subseteq\{1,\ldots,i\}$ and
$s$ columns $z_1,\ldots,z_s$. Complete these columns with the coordinate
vectors $e_j$ for $j\notin I$. In the chosen basis, the resulting
$d\times d$ determinant is, up to sign, the given minor. Each $e_j$
represents the vector $h_j\in K$, and each $z_k$ belongs to $K$. Since
$h_1,\ldots,h_d$ is a maximum-determinant basis, the absolute value of
this determinant is at most one. The minor is an integer, so it belongs
to $\{-1,0,1\}$, as claimed.

By Lemma~\ref{lem:heller}, there are at most $\binom{i+1}{2}$ distinct
nonzero elements of $K\cap\Gamma_i$ up to sign. By the lattice property,
each such element is a vertex of $K$, and hence has the unique
representation~\eqref{eq:unique-difference}. It follows that at most
$\binom{i+1}{2}$ unordered pairs of points of $A$ can have their difference
in $\Gamma_i$.

Let the nonempty fibres of $A$ under $\pi_i$ have cardinalities
$m_1,\ldots,m_q$. Then $q=\abs{\pi_i A}$ and
$\abs{A}-q=\sum_{j=1}^q(m_j-1)$, since
$\abs{A}=\sum_{j=1}^q m_j$. Each pair of distinct points in one fibre has
difference in $(K\cap\Gamma_i)\setminus\{0\}$. The uniqueness in
\eqref{eq:unique-difference} shows that distinct unordered pairs give
distinct directions up to sign. Therefore
\[
  \sum_{j=1}^q\binom{m_j}{2}\leq\binom{i+1}{2}.
\]
Since $m-1\leq\binom{m}{2}$ for every integer $m\geq1$, we conclude that
\begin{equation}\label{eq:quotient-loss}
  \abs{\pi_i A}\geq\abs{A}-\binom{i+1}{2}.
\end{equation}

For $i=0$, we have $\abs{\pi_0 A}=\abs{A}$. Combining
\eqref{eq:main-period-sum} and~\eqref{eq:quotient-loss}, we obtain
\[
  \begin{aligned}
    \abs{A+T}
    &\geq (d+1)\abs{A}-\sum_{i=1}^d\binom{i+1}{2}\\
    &=(d+1)\abs{A}-\binom{d+2}{3},
  \end{aligned}
\]
which proves the theorem.
\end{proof}

\section{Sharpness and further remarks}

\begin{mypropo}\label{prop:sharp-budget}
For every $d\geq1$, the translate budget $2d$ is necessary for an
inequality of the form
\[
  \abs{X+T}\geq(d+1)\abs{X}-C_d,
\]
where $C_d$ depends only on $d$ and $T$ is required to be a subset of
$\vertp(\conv X)$.
\end{mypropo}

\begin{proof}
Let $U=\{u_1,\ldots,u_d\}\subseteq\R^{d-1}$ be affinely independent, and
put
\[
  X_N=U\times\{0,1,\ldots,N-1\}.
\]
The unordered pair sums in $U+U$ are all distinct, so
$\abs{U+U}=\binom{d+1}{2}$. Each fibre of $X_N+X_N$ over a point of
$U+U$ has $2N-1$ elements. Consequently,
\begin{equation}\label{eq:prism-sum}
  \abs{X_N+X_N}
  =\binom{d+1}{2}(2N-1)
  =(d+1)\abs{X_N}-\binom{d+1}{2}.
\end{equation}

The polytope $\conv X_N$ has exactly two vertices above each $u_i$,
corresponding to heights $0$ and $N-1$. If $T\subseteq\vertp(\conv X_N)$
has fewer than $2d$ elements, then for some $i$ it contains at most one
of these two vertices. Since the pair sums in $U+U$ are distinct, only
points of $T$ lying above $u_i$ can contribute to the fibre of $X_N+T$
over $2u_i$. That fibre therefore has at most $N$ elements, whereas the
corresponding fibre of $X_N+X_N$ has $2N-1$ elements. Thus
\[
  \abs{X_N+T}\leq\abs{X_N+X_N}-(N-1).
\]
Letting $N$ tend to infinity proves the proposition.
\end{proof}

\begin{myrem}[Why the choice of maximizing basis matters]
A maximum-determinant basis need not satisfy the lattice conclusion of
Lemma~\ref{lem:vertex-lattice}. For example, in $\R^3$ let
\[
  K=\conv\bigl(\{\pm e_1,\pm e_2,\pm e_3\}
  \cup\{\pm(1,1,\tfrac14),\pm(1,1,-\tfrac14)\}\bigr).
\]
The standard basis is a maximum-determinant basis. A triple consisting of
one additional vertex and two coordinate vectors has determinant of
absolute value at most one; a triple consisting of two additional vertices
and one coordinate vector has determinant of absolute value at most $1/2$;
and any triple of additional vertices has determinant zero. Nevertheless,
\[
  e_1+e_2=\tfrac12(1,1,\tfrac14)+\tfrac12(1,1,-\tfrac14)
\]
is a nonvertex lattice point on an edge of $K$.

For $P=\tfrac12K$, we have $P-P=K$. If
$a=(1,1,\tfrac14)$ and $b=(1,1,-\tfrac14)$, then for every
$s\in[0,1]$ the points
\[
  x_s=\tfrac12((1-s)a+sb),\qquad
  y_s=-\tfrac12(sa+(1-s)b)
\]
lie on two opposite parallel edges of $P$ and satisfy
\[
  x_s-y_s=\tfrac12(a+b)=e_1+e_2.
\]
Thus arbitrarily many distinct unordered pairs of points of $P$ can have
the same difference. This is precisely the type of identification that
must be excluded in the construction of Lemma~\ref{lem:vertex-lattice}.
\end{myrem}
\medskip
\noindent\textbf{AI Use.}
The proofs presented in this paper were developed by
OpenAI GPT-6.2 Astra. The author has fully understood
the mathematical content of the paper and, with the
assistance of the AI, carried out the preliminary
organization and preparation of the manuscript. The
author takes full responsibility for the contents of
this paper. This version is made publicly available on
Hexagon to facilitate the dissemination of the results
and their accessibility to the mathematical community.
\printbibliography

\end{document}